\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\D}{\mathcal D}
\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\title{An exact classical-label--noisy-carrier tradeoff\protect\\
for a four-row prepare-and-measure task}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{Revision 3 -- 27 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We consider a one-use, four-row prepare-and-measure task in which a sender with a
fair binary outcome transmits one of at most three classical labels and a qubit
through a known depolarizing channel of retention $s\in[0,1]$. The receiver chooses one of two binary measurements.
We first exclude shared randomness and additional carriers,
then allow an explicitly counted input-independent discrete shared
seed while requiring sender fairness conditional on every seed value. For the specified target of perfect
same-basis correlations and fair cross-basis outcomes, we determine the no-seed
minimum maximum-entry error of the joint tables exactly:
\[
 e(s)=\frac{1-s}{2\bigl(5-s+\sqrt{17+6s-7s^2}\bigr)}.
\]
A single physical protocol family with commuting transmitted states attains
this value throughout the interval. The converse allows arbitrary conditional
qubit encoders and label-dependent binary POVMs. Its decisive constraints
use the same branch weights for both the actual Bloch responses and their
centers: for competing errors the center distance from a required face is at
most $4e/(1-s)<1/4$. A strict outside-corner weight bound rules out the
opposite-corner arrangement; two pairs of supporting inequalities then fix
the sharp scalar root, even when lower response endpoints have either sign.
For $s<1$, equality forces one label-center triple up to axial symmetry and
label permutation, not a unique instrument. The error decreases to zero
as $e(s)=(1-s)/16-(1-s)^2/64+O((1-s)^3)$.
For exact reproduction with a counted discrete seed and any $s<1$,
the largest possible seed atom is $1/2$: the minimum shared
min-entropy and Shannon entropy are both one bit.
Full-rank channel outputs force scalar observables on saturated
rows, and every three-label face cover locks at least two cross
responses. A fair shared bit attains the bound with scalar effects
and a fixed transmitted qubit; at $s=1$ a constant seed suffices.
For a fixed discrete law with a largest atom $p\geq1/2$,
we also determine the sharp finite-error frontier, independent
of the other atom weights. With $R=(1-s)/(1+s)$ and
$h=(2p-1)/p$, it is
\[
 E(s,p)=\frac{pRh^2}{2\left(2+3Rh+
                 \sqrt{4+12Rh+R^2h^2}\right)}.
\]
The error is uniformly of quadratic order
$(1-s)(2p-1)^2$ (rather than linear in $2p-1$), with
$E(s,p)/(p-1/2)^2\to R$ at fixed $s<1$.
A single unsplit heavy-atom architecture and the same scalar
architecture on every tail atom attain it.
The result is a calibrated label/direct-carrier tradeoff, not an intrinsic
quantum advantage or an unrestricted temporal-memory witness.
\end{abstract}

\section{Introduction}
Prepare-and-measure dimension tests ask which observed probabilities can be
generated with limited transmitted resources. A fundamental distinction is
whether preparation and measurement devices share auxiliary randomness.
Gallego \emph{et al.}\ distinguish the independent and correlated scenarios and
develop linear dimension witnesses using the convexified one
\cite{gallego}. Bowles, Quintino and Brunner study the nonconvex
independent-device scenario by nonlinear determinant witnesses
\cite{bowles}; de Vicente treats shared randomness and communication
dimension separately and relates nonnegative and positive-semidefinite
rank to dimension bounds \cite{devicente}. These frameworks make the
resource assumption essential.

Here the carrier is not an unknown system whose dimension is to be inferred.
We prescribe \emph{both} a noiseless classical label alphabet of cardinality at most
three and a direct qubit subject to a known depolarizing channel. We ask how
accurately the full normalized joint table of one fixed four-row task can be
reproduced with this resource, without an uncounted common random seed.
We then allow a common discrete seed as a separately counted resource.
Its law is independent of the bases and the sender sign must remain
fair even conditional on each seed atom. For exact reproduction,
we ask how large any seed atom can be, and hence how much shared
min-entropy and Shannon entropy are required.
For approximate reproduction we subsequently fix the entire law
with a largest atom of mass $p\geq1/2$ and ask for the sharp
weighted maximum-entry error, using one fixed legal architecture
per existing atom. This distinguishes the finite-error frontier
from an optimization that freely refines or changes the seed law.
The table has rank three but nonnegative rank four; the latter algebraic
fact alone addresses neither a noisy direct carrier nor a sharp distance
to the causal class. The task can be reproduced by ordinary sequential
measurements on one qubit with no environmental memory when the direct
carrier is noiseless. Our claim therefore concerns the tradeoff of the
specified resources, rather than the necessity of quantum memory.

We give a closed formula for the optimal maximum-entry error over the
entire noise interval, a matching legal encoder and receiver, and a
rigidity statement for label centers at every nonzero noise level. The
converse is geometric but does not assume symmetric encoders, jointly
independent coordinates, or extremal measurements. The treatment of the
endpoint and the exact-support obstruction are given separately. Section~\ref{sec:counted-seed} gives the sharp exact boundary for the
counted-seed extension, using branchwise saturation, actual physical
cross intervals and an exhaustive label-face cover argument.
Section~\ref{sec:robust-seed} determines the exact weighted
finite-error frontier for every fixed law with a heavy atom
$p\geq1/2$, by projecting aggregate errors onto that atom,
rebuilding the center geometry and signed support inequalities
with the shrinking heavy-atom margin, and constructing actual
qubit instruments without splitting any atom.
The uniform quadratic scale connects the exact half-atom
threshold to the no-seed optimum and the noiseless endpoint.
A self-contained comparison with related work is included in
Sec.~\ref{sec:scope}.

\section{Operational model and error convention}\label{sec:model}
The sender receives a basis $a\in\{Z,X\}$, produces a fair sign
$x\in\{-1,+1\}$ conditional on $a$, and sends a label $\lambda$ from a set
$\Lambda$ with $|\Lambda|\leq 3$ together with one qubit. The receiver
independently selects a basis $b\in\{Z,X\}$ and returns
$y\in\{-1,+1\}$. A row is $i=(a,x)$ and a column is $(b,y)$.
We use the order $(Z+,Z-,X+,X-)$ for both sides. The target is
\begin{equation}
 M=\frac14\begin{pmatrix}
 2&0&1&1\\
 0&2&1&1\\
 1&1&2&0\\
 1&1&0&2
 \end{pmatrix}.
 \label{eq:target}
\end{equation}
It is a table of joint outcomes conditional on the two chosen bases,
not conditional on the sender's generated sign. Every $2\times2$ basis
block sums to one, and the two columns of either fixed receiver basis
sum to $1/2$ in each row.

The direct transmission is the known channel
\begin{equation}
 \D_s(\rho)=s\rho+(1-s)I/2,\qquad 0\leq s\leq 1,
 \label{eq:depol}
\end{equation}
on normalized qubit states. The encoder may depend arbitrarily on the
sender's basis and sign, but not on the receiver's basis. Its label
probabilities are $p_{i\lambda}\geq0$, $\sum_\lambda p_{i\lambda}=1$,
and conditional qubit states are $\rho_{i\lambda}\geq0$,
$\Tr\rho_{i\lambda}=1$. The receiver has arbitrary binary POVMs
$E_{\lambda b,y}\geq0$ with
$E_{\lambda b,+}+E_{\lambda b,-}=I$; these are fixed for all rows and
depend only on the received label and receiver basis. There is no
uncounted shared classical seed, prior entanglement, extra side channel,
or postselection. Sender private randomness is absorbed into conditional
states and label probabilities; receiver independent private randomness
and local processing are absorbed into its POVM. Zero-weight branches
may have any normalized state. Thus the complete legal joint law is
\begin{equation}
 N_{i,(b,y)}=\frac12\sum_{\lambda}p_{i\lambda}
 \Tr\!\left[E_{\lambda b,y}\D_s(\rho_{i\lambda})\right].
 \label{eq:law}
\end{equation}
This model fixes one use at a time and does not admit free
convexification over different encoder/receiver pairs.
This fixed-architecture convention defines the no-seed optimization
throughout Theorem~\ref{thm:main} and its proof. The separately
counted shared-seed extension is introduced only in
Sec.~\ref{sec:counted-seed}.

Define the optimum by
\begin{equation}
 e(s)=\min_{\mathrm{legal}}\norm{N-M}_{\max},\qquad
 \norm{K}_{\max}=\max_{i,j}|K_{ij}|.
 \label{eq:error}
\end{equation}
The minimum exists: padding to three labels with zero probabilities
gives a compact product of simplexes, density-matrix sets, and effect
sets, and the law is continuous.

For signed observables $O_{\lambda b}=E_{\lambda b,+}-E_{\lambda b,-}$
write
\begin{equation}
 r_{ib}=\sum_{\lambda}p_{i\lambda}
 \Tr\!\left[O_{\lambda b}\D_s(\rho_{i\lambda})\right],
 \quad R_i=(r_{iZ},r_{iX}) .
\end{equation}
Then $N_{i,(b,y)}=(1+y r_{ib})/4$. The four target response vectors are
\[T_i=(1,0),\ (-1,0),\ (0,1),\ (0,-1),\quad\text{respectively}.\]
For a particular legal protocol define
\begin{equation}
 d=\max_i\norm{R_i-T_i}_\infty
   =4\norm{N-M}_{\max}.
 \label{eq:norm}
\end{equation}
The factor four is essential; the corresponding error in probabilities
conditional also on the sender sign would be $d/2$.

In the Pauli representation,
\begin{equation}
 O_{\lambda b}=t_{\lambda b}I+\boldsymbol v_{\lambda b}\cdot\boldsymbol\sigma,
 \qquad |t_{\lambda b}|+|\boldsymbol v_{\lambda b}|\leq1,
 \label{eq:pauli}
\end{equation}
because its eigenvalues lie in $[-1,1]$. Define the center of label
$\lambda$ to be $(t_{\lambda Z},t_{\lambda X})\in[-1,1]^2$.
For a normalized input of Bloch vector $\boldsymbol w$ the signed branch
expectation is $t+s\boldsymbol v\cdot\boldsymbol w$ and hence lies in the interval
\begin{equation}
 [\ell_s(t),h_s(t)]=
 [t-s(1-|t|),\ t+s(1-|t|)].
 \label{eq:rectangle}
\end{equation}
For necessity we enlarge each label's allowed pair of responses to the
product of these intervals. The actual two settings use the \emph{same}
Bloch vector for the given branch, and their weights $p_{i\lambda}$ are
common. A physical upper bound will be realized without the enlargement.

\section{Exact tradeoff and attaining physical protocol}\label{sec:upper}

\begin{theorem}[Exact minimax tradeoff]\label{thm:main}
For the model \eqref{eq:law} and target \eqref{eq:target}, throughout
$0\leq s\leq1$,
\begin{equation}
 \boxed{e(s)=\frac{1-s}{2\left(5-s+\sqrt{17+6s-7s^2}\right)}.}
 \label{eq:main}
\end{equation}
A three-label protocol with diagonal states and effects attains the
optimum for all $s$. At $s=1$ one label also suffices.
For each $s<1$ every optimal protocol has three distinct label centers,
which up to an axial symmetry and label permutation are
\begin{equation}
 (1,1),\qquad(-1,q),\qquad(q,-1),\qquad
 q=\frac{2d_*(s)+s}{1+s},\quad d_*(s)=4e(s).
 \label{eq:centers}
\end{equation}
This is a statement about centers, not uniqueness of the full
physical instrument.
\end{theorem}

We derive a candidate root without assuming optimality. Put
$\eps=1-s$ and, for $s<1$, define
\begin{equation}
 F(d)=\frac{1-3d}{1-d},\qquad
 G_s(d)=\frac{2\eps d+2s}{1+s},\qquad
 P_s(d)=2\eps d^2-(5-s)d+\eps.
 \label{eq:scalar}
\end{equation}
On $d<1$, $(1-d)(1+s)(F(d)-G_s(d))=P_s(d)$.
Since $P_s(0)=\eps>0$ and
\begin{equation}
 P_s(\eps/4)=\eps^2(\eps-2)/8<0
 \label{eq:quarter}
\end{equation}
for $0<\eps\leq1$, while $F$ is strictly decreasing and $G_s$ strictly
increasing on this interval, their equality has a unique root there.
It is the smaller quadratic root
\begin{align}
 d_*(s)
 &=\frac{5-s-\sqrt{(5-s)^2-8(1-s)^2}}{4(1-s)}\notag\\
 &=\frac{2(1-s)}{5-s+\sqrt{17+6s-7s^2}},
 \qquad 0<d_*(s)<\frac{1-s}{4}.
 \label{eq:dstar}
\end{align}
The rationalized expression extends continuously by $d_*(1)=0$.
The strict bound in \eqref{eq:dstar} will be the key to the global converse.

Set $d=d_*(s)$ for the following construction, and
\begin{equation}
 q=\frac{2d+s}{1+s},\qquad
 q_-=(1+s)q-s=2d,\qquad
 q_+=(1-s)q+s=F(d).
 \label{eq:q}
\end{equation}
For $s<1$, $q,q_-,q_+\in(0,1)$; at $s=1$ these become
$q=1/2$, $q_-=0$, $q_+=1$. On the transmitted qubit choose the fixed
Pauli operator $Z_0=\diag(1,-1)$. The three labels $A,B,C$ have
receiver signed observables
\begin{center}
\begin{tabular}{c cc}
\toprule
Label & $O_{\lambda Z}$ & $O_{\lambda X}$\\
\midrule
$A$ & $I$ & $I$\\
$B$ & $-I$ & $qI+(1-q)Z_0$\\
$C$ & $qI+(1-q)Z_0$ & $-I$\\
\bottomrule
\end{tabular}
\end{center}
Each pair of effects is $(I\pm O)/2$. The nonconstant plus effect is
$\diag(1,q)$ and minus effect is $\diag(0,1-q)$; all are positive
and individually normalized. Sending $|0\rangle$ or $|1\rangle$
through \eqref{eq:depol} makes the nonconstant signed expectation
$q_+$ or $q_-$ respectively. The other coordinate is deterministic
for that \emph{same} transmitted state.

The sender's label probabilities conditional on its fair sign are
\begin{equation}
 p=\frac{1+d}{2},\quad w=\frac{d}{1+2d},\qquad
 \begin{array}{c|ccc|c}
 i & A & B & C & \text{state on used }B,C\\ \hline
 Z+ & p & 0 & 1-p & |0\rangle\\
 Z- & 0 & 1-w & w & |1\rangle\\
 X+ & p & 1-p & 0 & |0\rangle\\
 X- & 0 & w & 1-w & |1\rangle
 \end{array}.
 \label{eq:weights}
\end{equation}
Label $A$ can send any fixed state. Each row is normalized and all
probabilities are nonnegative. The $Z+$ row mixes $(1,1)$ with
$(q_+,-1)$, giving $(p+(1-p)q_+,2p-1)=(1-d,d)$.
The $Z-$ row mixes $(-1,q_-)$ and $(q_-,-1)$, giving
$(-1+w(1+q_-),q_--w(1+q_-))=(-1+d,d)$.
The $X$ rows exchange coordinates. The actual joint table is therefore
\begin{equation}
 N_* = \frac14\begin{pmatrix}
 2-d&d&1+d&1-d\\
 d&2-d&1+d&1-d\\
 1+d&1-d&2-d&d\\
 1+d&1-d&d&2-d
 \end{pmatrix}.
 \label{eq:attain}
\end{equation}
Every entry differs from \eqref{eq:target} in absolute value by $d/4$.
This proves $e(s)\leq d_*(s)/4$ throughout the interval, using one
consistent physical state per branch and no extra communication.
The converse and center rigidity are proved next.

\section{Noise-scaled center constraint and geometry}\label{sec:geometry}

Fix $s<1$ and consider any candidate with error $d\leq d_*(s)$,
since a worse candidate already satisfies the desired lower bound.
Write
\begin{equation}
 k=\frac{d}{1-s},\qquad L=1-k,\qquad
 v_0=1-(1+s)k .
 \label{eq:k}
\end{equation}
By \eqref{eq:dstar}, $0\leq k<1/4$, $L>3/4$, $v_0>1/2$ and
$d<1/4$. This regime is uniform in $s<1$, not only near complete
depolarization. Dividing by $1-s$ is done at each fixed $s<1$.

\begin{lemma}[Same-weight center and outside-corner constraints]
\label{lem:geometry}
Each of the four near-face conditions $x\geq L$, $x\leq-L$,
$y\geq L$, $y\leq-L$ is reached by some label center.
After a single axial symmetry and label permutation the three centers
must have the form
\begin{equation}
\begin{gathered}
 A=(a,h),\quad a,h\geq L,\\
 B=(B_x,b),\quad B_x\leq-L,\ b>0,\qquad
 C=(c,C_y),\quad C_y\leq-L,\ c>0 .
\end{gathered}
 \label{eq:geom}
\end{equation}
In fact $b,c\geq1/8$ in this candidate regime.
\end{lemma}
\begin{proof}
For a signed observable whose eigenvalues are in $[-1,1]$ and
center is $t$, the branch response $z$ satisfies
\begin{equation}
 z\leq s+(1-s)t,\qquad -z\leq s-(1-s)t.
 \label{eq:scaled}
\end{equation}
Indeed $\Tr[O\D_s(\rho)]=s\Tr(O\rho)+(1-s)t$;
apply the same formula to $-O$. These inequalities also hold throughout
the interval \eqref{eq:rectangle}. Thus the $+x$ target row requires
\[
 1-d\leq R_{i,x}\leq s+(1-s)\sum_\lambda p_{i\lambda}t_{\lambda Z},
 \qquad \sum_\lambda p_{i\lambda}t_{\lambda Z}\geq L .
\]
The analogous signed mean-center requirements hold for the other
three rows. The means and actual responses use precisely the same
weights, not a different decomposition for each measurement.
Each required face must be reached by some center. A single center
cannot cover opposite faces; four faces and at most three labels
force an adjacent pair on one label. Relabeling the axes and signs
of the whole task allows $A=(a,h)$ with $a,h\geq L$. No averaging
over relabeled strategies occurs.

Any branch of $A$ has both its coordinates at least $v_0$, by
\eqref{eq:rectangle}. In the $+x$ target row let $W_A$ denote the
total weight of labels other than $A$. All other branch coordinates
are at least $-1$, whereas the actual cross-coordinate $R_{i,y}$
is at most $d$. Hence
\begin{equation}
 d\geq R_{i,y}\geq(1-W_A)v_0-W_A,
 \quad W_A\geq W_0:=\frac{1-2k}{2-(1+s)k}>k .
 \label{eq:outside}
\end{equation}
The final strict sign follows from the positive denominator and
$1-4k+(1+s)k^2>0$ on $0\leq k\leq1/4$.
If all outside-$A$ centers had $x\leq0$, the mean center of this
row would be at most $1-W_A<1-k$, a contradiction. Some outside-$A$
center has positive $x$. The $+y$ row analogously forces an
outside-$A$ center with positive $y$.

The $-x$ and $-y$ face witnesses differ from $A$. Suppose a single
label $B$ covered both, with both coordinates at most $-L$.
Apply \eqref{eq:outside} after reversing both signs at the $-x$
row: the weight outside $B$ is larger than $k$, so some
outside-$B$ center has negative $x$. The $+x$ condition requires
a third label with positive $x$ (since $B_x<0$); the $-x$
condition requires that very label to have negative $x$
(since $a>0$). This is impossible. Without a third label
the first requirement already fails. Thus the left- and
bottom-covering labels are distinct, $B$ and $C$, giving
all three labels. The outside-$A$ positivity conditions then
give $c>0$ and $b>0$. This proves \eqref{eq:geom} without
assuming that the remaining centers cover no other faces.

We also record an explicit uniform margin used below. By
$k\leq1/4$ and $s\geq0$,
\[
 W_0\geq\frac27,
 \quad 7(1-2k)-2[2-(1+s)k]=3-(12-2s)k\geq0 .
\]
Both outside-$A$ centers in the $+x$ mean have $x\leq c$,
so $1-k\leq 1-(1-c)W_A$. Consequently
$c\geq1-k/W_A\geq1-7k/2\geq1/8$.
The same argument at the $+y$ row bounds $b$.
\end{proof}

For the geometry in \eqref{eq:geom}, define for positive $t$
\begin{equation}
 U(t)=(1-s)t+s,\qquad V(t)=(1+s)t-s,
 \qquad
 b_+=U(b),\ c_+=U(c),\ b_-=V(b),\ c_-=V(c).
 \label{eq:UV}
\end{equation}
The plus endpoints are positive; the minus endpoints need
not be positive for large $s$. Every branch of $B$ has $x\leq-v_0$,
every branch of $C$ has $y\leq-v_0$. We have the identities
\begin{equation}
 U(L)=1-d,\qquad V(L)=v_0,\qquad V(L)-d=1-2k>1/2.
 \label{eq:ids}
\end{equation}

\section{Global converse by support inequalities}\label{sec:converse}
Use the notation of Lemma~\ref{lem:geometry}. We obtain one
constraint on the sum of upper endpoints and another on the sum
of lower endpoints, without requiring symmetric row weights.

\subsection{Positive target rows}
Let $X_A=U(a)\geq1-d$. If $c_+\geq X_A$ then the inequality
below is automatic. Otherwise, the affine half-plane
\begin{equation}
 x\leq c_++\frac{(X_A-c_+)(y+1)}{1+V(h)}
 \label{eq:supportplus}
\end{equation}
contains every branch of all three label rectangles.
For $A$, this follows from $x\leq X_A$, $y\geq V(h)$.
For $C$ the right side is at least $c_+$ as $y\geq-1$.
For $B$ it is positive whereas $x\leq-v_0$.
The slope is nonnegative and the support inequality survives arbitrary
convex combinations. Plug in the $+x$ response, for which $x\geq1-d$
and $y\leq d$. Rearrangement, with positive denominator by
\eqref{eq:ids}, gives
\begin{equation}
 c_+\geq1-d-\frac{(1+d)(U(a)-1+d)}{V(h)-d}.
 \label{eq:P_x}
\end{equation}
As the numerator is nonnegative, this also covers the trivial
case $c_+\geq X_A$. Interchanging $x,y$ and $B,C$ proves
\begin{equation}
 b_+\geq1-d-\frac{(1+d)(U(h)-1+d)}{V(a)-d}.
 \label{eq:P_y}
\end{equation}

It remains to control unequal $a,h$. If $k>0$, write
$a=L+\alpha k$, $h=L+\beta k$ with $\alpha,\beta\in[0,1]$.
Putting $m=1-2k$, $n=(1+s)k$, the sum of the two ratios in
\eqref{eq:P_x}--\eqref{eq:P_y}, omitting the factor $1+d$, is
\begin{equation}
 Q=d\left(\frac{\alpha}{m+n\beta}
             +\frac{\beta}{m+n\alpha}\right).
 \label{eq:Q}
\end{equation}
For fixed one coordinate this function of the other is a sum
of affine and convex inverse-affine terms, with a nonnegative
coefficient and positive denominator. Thus separate chord
bounds imply it is no larger than the bilinear interpolation of its
four corner values
\[
 0,\qquad \frac{d}{m},\qquad \frac{d}{m},\qquad \frac{2d}{1-d}.
\]
Here $m+n=1-d$, and $2m=2(1-2k)\geq1\geq1-d$ shows the last
corner is maximal. If $k=0$, the original ratios vanish so the
same bound holds. As a result,
\begin{equation}
 S_+:=b_++c_+\geq2(1-d)-(1+d)\frac{2d}{1-d}
            =2\frac{1-3d}{1-d}=2F(d).
 \label{eq:P}
\end{equation}
No joint convexity or symmetry assumption was used. For $d>0$
the corner maximum is strict against the other three corners,
so equality in \eqref{eq:P} forces $a=h=1$ by the nonnegative
bilinear chord weights.

\subsection{Negative target rows with signed lower endpoints}
Write $u=b_-$, $v=c_-$, $S_-=u+v$. Irrespective of their signs,
$u,v\in(-1,1]$. In fact Lemma~\ref{lem:geometry} gives
$u,v\geq (1+s)/8-s\geq-3/4$, so $2+S_-\geq1/2$
uniformly. Pointwise positivity alone is enough for the following
division; this explicit margin avoids any implicit endpoint singularity.

The linear functional
\begin{equation}
 H(x,y)=(1+u)x+(1+v)y
 \label{eq:H}
\end{equation}
is bounded below by $uv-1$ on all three rectangles.
Both coefficients are positive; for $B$ use $x\geq-1$, $y\geq u$
and for $C$ use $x\geq v$, $y\geq-1$. On $A$ both coordinates
are positive and $uv-1\leq0$. Apply the lower bound
to the $-x$ and $-y$ rows, where respectively
$x\leq-1+d, y\leq d$ and $x\leq d,y\leq-1+d$. It gives
\begin{align}
 u(1+v)&\leq d(2+S_-),\notag\\
 v(1+u)&\leq d(2+S_-).
 \label{eq:negative}
\end{align}
For $\Delta=|u-v|$ an elementary identity is
\begin{equation}
 \max\{u(1+v),v(1+u)\}
 =\frac{S_-(2+S_-)+\Delta(2-\Delta)}4.
 \label{eq:delta}
\end{equation}
Since $0\leq\Delta<2$, comparison with \eqref{eq:negative}
and division by $2+S_->0$ yield the second support inequality
\begin{equation}
 S_-=b_-+c_-\leq4d .
 \label{eq:N}
\end{equation}
This holds even if either lower endpoint or their sum is negative.
At equality, \eqref{eq:delta} implies $\Delta=0$, hence $u=v=2d$.

\subsection{Closure of the bound}
The endpoint relation, for positive $t$, is exactly
\begin{equation}
 U(t)=\frac{1-s}{1+s}V(t)+\frac{2s}{1+s}.
 \label{eq:affine}
\end{equation}
Combining \eqref{eq:P}, \eqref{eq:N}, and \eqref{eq:affine}
gives the scalar necessity
\begin{equation}
 2F(d)\leq S_+
 =\frac{1-s}{1+s}S_-+\frac{4s}{1+s}
 \leq \frac{4(1-s)d+4s}{1+s}.
 \label{eq:closure}
\end{equation}
Thus $F(d)\leq G_s(d)$ with the functions in \eqref{eq:scalar},
and by their strict monotonicity $d\geq d_*(s)$. This holds for
every candidate $d\leq d_*(s)$; the others are already above the bound.
Together with the actual upper bound in Sec.~\ref{sec:upper}
and \eqref{eq:norm}, this proves \eqref{eq:main} for $s<1$.
The lower bound allowed an enlargement to rectangles, yet the exact
boundary was attained by a shared-state physical protocol, not by
treating independent response coordinates as an admissible carrier.

\section{Equality and the noiseless endpoint}\label{sec:equality}
Fix $s<1$ and an optimal physical protocol. Then $d=d_*(s)>0$
and the coefficient $(1-s)/(1+s)>0$ in \eqref{eq:closure}
forces equality of both support bounds.
The strict corner maximum in \eqref{eq:Q} thereby forces
$a=h=1$. Equality in \eqref{eq:N} gives $b_-=c_-=2d$,
so $b=c=q$ by injectivity of $V$. Their upper endpoints equal
$q_+=F(d)\in(0,1)$.

It remains to constrain the other coordinates of $B,C$ rather
than only their actual responses. At $A=(1,1)$,
\eqref{eq:supportplus} becomes
\[
 x\leq q_++(1-q_+)(y+1)/2.
\]
Its right side at $y=d$ equals $1-d$; the $+x$ row has
$x\geq1-d$, $y\leq d$, so it must lie on this support line.
The $B$ rectangle is strictly below it, hence has zero weight
in this row. The $A$ response is exactly $(1,1)$; the row must
give positive weight to $C$ since its cross-coordinate $y=d<1$.
On $C$, the support line can be met only at $(q_+,-1)$:
$x\leq q_+$, $y\geq-1$ and the slope is strictly positive.
Thus $y=-1$ is realized on $C$ with positive weight. When $s<1$,
the signed inequality \eqref{eq:scaled} with the $C$ center $C_y$
implies $1\leq s-(1-s)C_y$, forcing $C_y=-1$.
Repeating the argument in the $+y$ row forces $B_x=-1$.
This proves the label-center conclusion \eqref{eq:centers},
including that fewer than three labels cannot attain the optimum
for $s<1$. The proof neither claims uniqueness of instruments
nor counts arbitrary local randomness as an additional label.

At $s=1$ the construction \eqref{eq:weights} with $d=0$, $q=1/2$
is physical and gives $N_*=M$ exactly. Zero probabilities just
remove branches. No limiting rectangle argument is needed.
A second, one-label, exact protocol sends the $Z$ or $X$ eigenstate
corresponding to the sender sign and reads with the ideal projective
$Z$ or $X$ measurement. Writing $P_i$ for these rank-one
projectors, the joint table is $N_{ij}=\tfrac12\Tr(P_iP_j)=M_{ij}$.
This also occurs in sequential direct measurement of one qubit
initially in $I/2$. Nonnegativity gives the converse for the
error at this endpoint. The center uniqueness inference does not
apply at $s=1$, completing Theorem~\ref{thm:main}.

\section{Exact reproduction with counted shared randomness}
\label{sec:counted-seed}

Theorem~\ref{thm:main} optimizes approximation with a fixed encoder and
receiver architecture and no common random seed. We now change only that
resource assumption, and ask for exact reproduction of \eqref{eq:target}.
The shared randomness is explicitly counted, separately from the label
alphabet and the calibrated direct carrier.

\subsection{Seed-conditioned operational model}

Let $K$ be a discrete common seed with finite or countable positive
probabilities $w_k$, $\sum_k w_k=1$. It is drawn independently of the
chosen bases, and the sender sign must be fair for each seed value:
$\Pr(x\mid a,k)=1/2$. The receiver chooses its basis independently.
Consequently $\Pr(k,x\mid a,b)=w_k/2$ and
$\Pr(k\mid a,x,b)=w_k$. In particular a seed may not steer the sign or
omit rows. Fairness only after averaging over the seed would be a
different operational assumption.

Conditional on $k$, the encoder and receiver may use arbitrary legal
seed-dependent operations of Sec.~\ref{sec:model}, with at most three
labels and exactly one actual qubit sent through the same
$\D_s$ of \eqref{eq:depol}. The encoder is independent of $b$;
the receiver effects depend only on $k,\lambda,b$, not on the row.
No additional common coin, prior entanglement, other side channel or
postselection is permitted. Independent private randomness is absorbed
as in the original model. Write the conditional joint table and the
observed table as
\begin{equation}
 N^k_{i,(b,y)}=\frac12\sum_\lambda p^k_{i\lambda}
 \Tr[E^k_{\lambda b,y}\D_s(\rho^k_{i\lambda})],
 \qquad N=\sum_k w_k N^k .
 \label{eq:seed-law}
\end{equation}
The conditional label weights sum to one, states have unit trace,
and $E^k_{\lambda b,+}+E^k_{\lambda b,-}=I$.
Every row of each $N^k$ sums to $1/2$ within either receiver basis.
Only the complete label- and seed-averaged table $N$ is compared
with $M$.

For $O^k_{\lambda b}=E^k_{\lambda b,+}-E^k_{\lambda b,-}$, define
$r^k_{ib}=\sum_\lambda p^k_{i\lambda}\Tr[
 O^k_{\lambda b}\D_s(\rho^k_{i\lambda})]$. Thus
$N^k_{i,(b,y)}=(1+y r^k_{ib})/4$, with the joint normalization of
\eqref{eq:norm}. If $N=M$, its forbidden same-basis entries vanish.
Nonnegativity in \eqref{eq:seed-law} forces each of these entries to
vanish in every positive-weight seed branch, even for countably many
atoms. Equivalently,
\begin{equation}
 r^k_{(a,x),a}=x\quad\text{for every }k,a,x .
 \label{eq:seed-saturation}
\end{equation}
This follows because the same weights apply to all rows and both
measurements, and no row is absent within a branch.
Define the cross-response vector in the inherited row order,
\begin{equation}
 c^k=(r^k_{Z+,X},r^k_{Z-,X},r^k_{X+,Z},r^k_{X-,Z}).
 \label{eq:seed-cross}
\end{equation}
Subject to \eqref{eq:seed-saturation}, the remaining exact requirements
are precisely $\sum_k w_k c^k=0$.

Let $p_{\max}(s)$ denote the supremum, over exact legal discrete-seed
protocols, of their largest seed atom. For such a distribution define
$H_\infty(K)=-\log_2(\max_k w_k)$ and
$H(K)=\sum_k w_k\log_2(1/w_k)$, allowing infinite Shannon entropy.
The maximum atom exists for a countable probability law: its positive
supremum has only finitely many weights exceeding half that supremum.

\begin{theorem}[Sharp counted-seed boundary]\label{thm:counted-seed}
For each fixed $0\leq s<1$,
\begin{equation}
 \boxed{p_{\max}(s)=\tfrac12,\qquad
 \min H_\infty(K)=\min H(K)=1\ \text{bit}.}
 \label{eq:seed-boundary}
\end{equation}
The supremum is attained. The Shannon-minimizing distribution is
uniquely a fair binary seed, up to relabeling and deletion of zero
atoms. Every distribution with largest atom $1/2$ is an attainable
min-entropy minimizer. Neither assertion implies uniqueness of
physical instruments. A fair bit attains the boundary with all three
labels used in each seed branch; two labels also suffice.
At $s=1$ a constant seed and one label suffice, so $p_{\max}(1)=1$
and both entropy minima are zero.
\end{theorem}

\subsection{Physical saturated faces and cross intervals}

\begin{lemma}[Scalar saturation]\label{lem:seed-scalar}
For $s<1$, if a Hermitian contraction $O$ satisfies
$\Tr[O\D_s(\rho)]=x$ for a normalized input and $x\in\{-1,+1\}$,
then $O=xI$. In a row satisfying \eqref{eq:seed-saturation}, every
positively used label has $O^k_{\lambda a}=xI$.
\end{lemma}
\begin{proof}
The channel output obeys $\D_s(\rho)\geq(1-s)I/2>0$.
Since $I-xO\geq0$,
\[
 0=\Tr[(I-xO)\D_s(\rho)]
 \geq \tfrac{1-s}{2}\Tr(I-xO)\geq0.
\]
The trace inequality uses positivity and does not require commutation.
A positive operator of trace zero is zero. Conversely $xI$ saturates
on every state. For a saturated row, the signed expectation is an
average of terms at most one; every positively weighted term must
itself equal one. This proves the result, including mixed inputs
and arbitrary binary POVMs.
\end{proof}

Suppress the seed index for a fixed branch. A label supports the
signed face $(a,x)$ exactly when $O_{\lambda a}=xI$.
For row $i=(a,x)$ let $L_i=\{\lambda:O_{\lambda a}=xI\}$.
All four sets are nonempty under \eqref{eq:seed-saturation}, and a
row uses only labels in its own set. Write $\bar a$ for the other basis.

\begin{lemma}[Physical cross intervals]\label{lem:seed-interval}
For fixed receiver observables covering all four signed faces, write
$O_{\lambda\bar a}=t_{\lambda\bar a}I+
\boldsymbol v_{\lambda\bar a}\cdot\boldsymbol\sigma$ as in
\eqref{eq:pauli}. The exact attainable cross-response of row $i$, using labels in
$L_i$, ranges over the interval
\begin{equation}
 I_i=[A_i,B_i]=\left[
 \min_{\lambda\in L_i}(t_{\lambda\bar a}
              -s|\boldsymbol v_{\lambda\bar a}|),
 \ \max_{\lambda\in L_i}(t_{\lambda\bar a}
              +s|\boldsymbol v_{\lambda\bar a}|)\right].
 \label{eq:seed-interval}
\end{equation}
The entire attainable cross-vector set for these same fixed POVMs
and saturated rows is the Cartesian product of the four intervals.
\end{lemma}
\begin{proof}
On a label in $L_i$, the same input Bloch vector $\boldsymbol u$,
$|\boldsymbol u|\leq1$, gives main response $x$ and cross-response
$t+s\boldsymbol v\cdot\boldsymbol u$. The latter ranges over
$[t-s|\boldsymbol v|,t+s|\boldsymbol v|]$, realized by cross-observable
eigenstates and their mixtures (a singleton if $s=0$ or
$\boldsymbol v=0$). Row label mixing yields the convex hull of
these finitely many real intervals. Both endpoints are attained;
mix their label/state choices to obtain any intermediate value.
If both endpoints are on one label, use the corresponding mixed
input. These choices preserve the main response using the same
state and weights for both bases. Encoder variables for different
rows are independent design variables; the receiver observables
remain fixed throughout. This proves the product assertion.
\end{proof}

At an interior center $-1<t<1$ the largest possible radius is
$s(1-|t|)$, attained by $O=tI+(1-|t|)Z_0$ with $Z_0=\diag(1,-1)$.
Both resulting endpoints are strictly inside $(-1,1)$ for $s<1$.
Indeed $|t|+s(1-|t|)<1$. A scalar extreme has a singleton
interval. These are physical intervals on the saturated face, not
the independent-coordinate enlargement used for necessity in the
approximate problem.

For fixed seed-dependent receiver POVMs covering all four faces,
Lemma~\ref{lem:seed-interval} gives the following exact encoder
feasibility criterion:
\begin{equation}
 \sum_k w_k A_i^k\leq0\leq\sum_k w_k B_i^k
 \quad\text{for every row }i .
 \label{eq:seed-criterion}
\end{equation}
Necessity follows by averaging. Conversely choose in branch $k$
the cross value $A_i^k+\theta_i(B_i^k-A_i^k)$, with common row
fraction $\theta_i=-\sum_k w_k A_i^k/\sum_k w_k(B_i^k-A_i^k)$
when the denominator is positive. It lies in $[0,1]$ by
\eqref{eq:seed-criterion}. If the denominator is zero both weighted
endpoints are zero, and choose either endpoint. The sums converge
absolutely and the lemma realizes each choice. This criterion is
conditional on specified measurements, not a classification of
all seed distributions by their largest atom alone.

\subsection{Exhaustive three-label cover and locked rows}

Record each label's face type by a pair in $\{-1,0,1\}^2$, for the
$Z$ and $X$ observables. A nonzero entry denotes the corresponding
scalar sign, and zero denotes absence of either scalar extreme,
not necessarily a zero observable. There are nine types: four
corners (two adjacent signed faces), four edge-only types (one),
and the interior type (none). Identical types on distinct labels
count separately.

\begin{lemma}[Locked cross-responses]\label{lem:seed-locked}
Any cover of all four signed faces by at most three labels has at
least two faces covered uniquely by a corner label. Thus each
saturated branch has at least two cross coordinates of magnitude
one, regardless of its qubit encoders.
\end{lemma}
\begin{proof}
Pad a smaller alphabet with dummy interior labels. The complete
three-slot classification is shown in Table~\ref{tab:seed-covers}.
With zero corners four faces cannot be covered. With one corner,
the two remaining slots must cover its two omitted faces separately,
leaving both original faces unique. With two corners, opposite
corners cover all four exactly once before adding the third slot,
which can duplicate at most one; distinct adjacent corners share
one face, so the remaining slot must supply the missing face and
the two noncommon corner faces remain unique. Coincident corners
cannot cover four faces with just one more noncorner. For three
distinct corners, the two faces incident to the missing square
corner occur once; if there is a repeated corner, the remaining
corner must be opposite for a cover, and both of its faces are
unique. Three coincident corners cannot cover. This includes
unused labels and multiplicities. For a uniquely covered face
of a corner, its row must use that label with probability one by
Lemma~\ref{lem:seed-scalar}. Its cross observable is the other
scalar sign and hence locks the cross response at that sign.
\end{proof}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}clp{.37\linewidth}c@{}}
\toprule
Corners & Configuration & Remaining coverage or obstruction & Locks\\
\midrule
0 & None & At most three faces & --\\
1 & Single & Two edge labels supply omitted faces & 2\\
2 & Opposite & Third interior or edge label & 4 or 3\\
2 & Distinct adjacent & Third edge supplies missing face & 2\\
2 & Coincident & Two faces missing; impossible & --\\
3 & All distinct & Two faces incident to missing corner unique & 2\\
3 & Repeat, opposite & Singleton opposite corner unique on both faces & 2\\
3 & Repeat, adjacent & Only three faces & --\\
3 & All coincident & Only two faces & --\\
\bottomrule
\end{tabular}
\caption{All three-slot face-cover cases, including repeated types.
A lock counts a face uniquely supplied by a corner; dashes are
impossible covers. Padding with an interior slot includes the
two-label cover by opposite corners.}
\label{tab:seed-covers}
\end{table}

\subsection{Atom ceiling, entropy, and equality}

Choose an arbitrary positive-weight atom $k_0$, of weight $w$.
By Lemma~\ref{lem:seed-locked} it has a locked row $i$ with
$c_i^{k_0}=\tau\in\{-1,+1\}$. Exact cancellation of
\eqref{eq:seed-cross} gives
\begin{equation}
 0=w+\sum_{k\ne k_0}w_k\tau c_i^k
 \geq w-\sum_{k\ne k_0}w_k=2w-1 .
 \label{eq:seed-atom}
\end{equation}
Thus every atom satisfies $w\leq1/2$, regardless of the number
of other atoms. Each atom uses its own locked row; there need not
be any common locked row across seeds.

If $w=1/2$, then $\sum_{k\ne k_0}w_k(1+\tau c_i^k)=0$.
Each term is nonnegative, so every other positive-weight branch
has $c_i^k=-\tau$. This holds on every extremal coordinate of
the chosen branch, including all its locked rows. On those rows,
every positively used label in the other branches must have
both required scalar observables by Lemma~\ref{lem:seed-scalar}.
For two atoms the weights must be exactly equal, and all four
cross coordinates must cancel pairwise. With two prescribed
POVM families this is feasible precisely when
$I_i^1\cap(-I_i^2)\ne\varnothing$ for every row, by
Lemma~\ref{lem:seed-interval}.

The bound gives $H_\infty(K)\geq1$ and
\[
 H(K)=\sum_k w_k\log_2(1/w_k)\geq\sum_k w_k=1 .
\]
The nonnegative gap can vanish only if every positive weight is
$1/2$, hence exactly two equiprobable atoms. This includes the
countable case and allows divergent entropy. To prove the sharpness
and characterize the attainable minimizing distributions, we
now give physical constructions.

\subsection{Attainment and the noiseless endpoint}

Choose one fair common bit $K=+$ or $-$ independently of the bases.
The sender generates its sign by a private fair coin conditional
on each seed. On every run it sends the actual fixed qubit
$|0\rangle\langle0|$ through $\D_s$, whose output is
$\diag((1+s)/2,(1-s)/2)$. A corner $(z,u)$ in the following
table prescribes the physical signed observables $(zI,uI)$,
with effects $(I\pm O)/2$:
\begin{center}
\begin{tabular}{c ccc c}
\toprule
Seed & $A$ & $B$ & $C$ & Labels on $Z+,Z-,X+,X-$\\
\midrule
$+$ & $(+,+)$ & $(-,+)$ & $(+,-)$ & $A,B,A,C$\\
$-$ & $(-,-)$ & $(+,-)$ & $(-,+)$ & $B,A,C,A$\\
\bottomrule
\end{tabular}
\end{center}
Here signs stand for $\pm1$. All effects are positive and
normalized; all three labels are used in each seed branch.
The encoder depends only on its row and seed, not on $b$.
Since a scalar effect has its scalar as expectation on every
normalized channel output, direct Born evaluation gives
\begin{equation}
 N^+=\frac12\begin{pmatrix}
 1&0&1&0\\0&1&1&0\\1&0&1&0\\1&0&0&1
 \end{pmatrix},\qquad
 N^-=\frac12\begin{pmatrix}
 1&0&0&1\\0&1&0&1\\0&1&1&0\\0&1&0&1
 \end{pmatrix}.
 \label{eq:seed-tables}
\end{equation}
Each row-basis sum is $1/2$, and the same-basis entries agree with
$M$ in both tables. The cross vectors are $(1,1,1,1)$ and
$(-1,-1,-1,-1)$, respectively. Thus $(N^++N^-)/2=M$ entry by
entry, for every $s\in[0,1]$.

In particular the ceiling \eqref{eq:seed-atom} is attained.
For any law with an atom of weight $1/2$, assign that atom the
first architecture and all remaining atoms the second; this
reproduces exactly the same average. Hence all such laws are
attainable min-entropy optimizers, but only the fair binary law
minimizes Shannon entropy. The instruments are not unique.

\begin{remark}[Two-label variant]\label{rem:seed-two}
Within the at-most-three-label model, one can instead use the
ordered corners $(+,+),(-,-)$ for seed $+$ and
$(+,-),(-,+)$ for seed $-$. Use the unique label providing the
required signed face, and the same fixed transmitted qubit as
above. The respective label sequences are $(1,2,1,2)$ and
$(1,2,2,1)$. The resulting branch tables are
\[
 \frac12\begin{pmatrix}1&0&1&0\\0&1&0&1\\1&0&1&0\\0&1&0&1\end{pmatrix},
 \qquad
 \frac12\begin{pmatrix}1&0&0&1\\0&1&1&0\\0&1&1&0\\1&0&0&1\end{pmatrix}.
\]
They obey the four saturated rows and have opposite cross vectors
$(1,-1,1,-1)$ and $(-1,1,-1,1)$. Their mean is $M$.
One label cannot cover four faces for $s<1$, even with
arbitrarily many common seed atoms.
\end{remark}

At $s=0$ the output is $I/2$ and the physical intervals reduce
to the hull of cross centers on the allowed labels; the proof
still holds. At $s=1$ strict output positivity is lost, so
Lemma~\ref{lem:seed-scalar} need not hold. Use the one-label
noiseless protocol of Sec.~\ref{sec:equality}: send the pure
eigenstate $P_i$ matching the row and perform the chosen ideal
projective measurement. A constant independent seed gives
$N_{ij}=\Tr(P_i P_j)/2=M_{ij}$, hence the trivial maximum atom
one and zero entropies are attained. This completes the proof of
Theorem~\ref{thm:counted-seed}.

\subsection{Relation to Rev1 and limits of the exact boundary}

For a constant seed the optimization reduces precisely to
Theorem~\ref{thm:main}, including its sharp positive approximate
error for $s<1$ and its label-center rigidity. In particular
$e(0)=(5-\sqrt{17})/16$, and \eqref{eq:expansion} gives
$e(1-\eps)=\eps/16-\eps^2/64+3\eps^3/256+O(\eps^4)$.
The exact seed entropy threshold stays at one bit for every
$s<1$, whereas the approximate no-seed error tends to zero.
There is no contradiction: strict output positivity, however
small its lower eigenvalue bound, excludes a nonzero forbidden
effect at an exact zero. Approximate branches need not cover
exact scalar faces. In particular the exact entropy threshold
is not a uniform positive separation at nonzero tolerance
near $s=1$.

The independent-device and convexified-device distinctions in
Refs.~\cite{gallego,bowles,devicente} explain why one must not
apply a fixed no-seed center geometry directly to an averaged
table. Here the new quantity is the largest possible coefficient
of an exact convex representation on a specified saturated face,
with separate counted labels and a prescribed physical channel.
Shared-randomness random access codes \cite{ambainisrac} likewise
coordinate encoders and decoders, but optimize recovery of
input bit strings rather than exact reproduction of this
four-row joint table. At $s=0$ each branch has a nonnegative
factorization of width at most three, and two branches permit
up to six factors (four in Remark~\ref{rem:seed-two}); this is
consistent with the nonnegative rank four of $M$ and the
nested-polygon framework \cite{gillis,gillisglineur}. The rank
obstruction alone does not bound an individual mixture weight.

Our theorem is an exact single-use resource boundary, not a
general dimension or temporal-memory witness, an amortized
randomness rate for repeated trials, or an intrinsic quantum
advantage. The attaining seed protocol effectively uses
classical corner responses. The exact boundary proved in this section is distinct from
the fixed-heavy-atom finite-error frontier established in
Sec.~\ref{sec:robust-seed}. No classification of fixed laws
with all atoms strictly below $1/2$, optimal approximate
Shannon-entropy tradeoff across arbitrary laws, continuous-seed
entropy notion, or finite-statistics inference is made.
In particular, aggregate fairness alone would not justify
\eqref{eq:seed-saturation} for all four rows of each seed.

\section{Sharp finite-error frontier for a fixed heavy seed atom}
\label{sec:robust-seed}

The exact ceiling of Theorem~\ref{thm:counted-seed} does not by
itself control approximate reproduction when a specified seed atom
is heavier than one half: approximate rows are not necessarily
saturated. We now solve the weighted minimax problem on that part
of the discrete-seed domain, using the same operational model and
joint-entry normalization. In particular, the seed law is fixed
before optimizing the conditional instruments, and its atoms
cannot be split into uncounted common random branches.

\subsection{Fixed-law frontier and candidate root}

Fix any finite or countable discrete law with a specified atom of
mass $p\in[1/2,1]$. This is necessarily a largest atom, with a
possible tie at $p=1/2$. The seed is independent of both bases,
the sender sign is fair conditional on every positive-weight atom
and sender basis, and each atom has one fixed architecture of
Sec.~\ref{sec:model}: at most three noiseless classical labels and
one actual qubit sent through the same $\D_s$. The encoder may
depend on the row and seed but not on the receiver basis. The
binary POVMs depend only on the seed, label and receiver basis.
Independent private randomness is allowed as in the original
model, but there is no further common seed, entanglement, side
channel or postselection. In the row and column order
$(Z+,Z-,X+,X-)$, the target remains
\[
 M=\frac14\begin{pmatrix}2&0&1&1\\0&2&1&1\\
 1&1&2&0\\1&1&0&2\end{pmatrix}.
\]
For this fixed law define the infimum of $\norm{N-M}_{\max}$
over its legal instruments, with $N$ given by \eqref{eq:seed-law}.
We will show that the infimum is attained and depends on the
law only through $p$; denote it by $E(s,p)$.

\begin{theorem}[Sharp heavy-atom minimax frontier]
\label{thm:robust-seed}
Put
\begin{equation}
 \eps=1-s,\quad R=\frac{1-s}{1+s},\quad
 t=\frac{1-p}{p},\quad h=1-t=\frac{2p-1}{p}.
 \label{eq:robust-params}
\end{equation}
For every fixed law as above and $0\leq s\leq1$,
\begin{equation}
 \boxed{E(s,p)=\frac p4 d_h,\qquad
 d_h=\frac{2Rh^2}{2+3Rh+\sqrt{4+12Rh+R^2h^2}}.}
 \label{eq:robust-main}
\end{equation}
When $s<1$ and $h>0$, $d_h$ is the unique root in $[0,h/2]$ of
\begin{equation}
 2d_h=R(h-d_h)(h-2d_h),\qquad 0<d_h<\eps h/4.
 \label{eq:robust-root}
\end{equation}
At $h=0$ or $s=1$, $d_h=0$. The exact minimum is attained without
atom splitting, for every fixed admissible tail law. Uniformly,
\begin{equation}
 \frac{3}{128}(1-s)(2p-1)^2\leq E(s,p)
 \leq\frac14(1-s)(2p-1)^2.
 \label{eq:robust-uniform}
\end{equation}
For $Rh>0$ the leading coefficient has the uniform relative bound
\begin{equation}
 1-\frac32 Rh\leq
 \frac{E(s,p)}{R(2p-1)^2/(8p)}\leq1.
 \label{eq:robust-relative}
\end{equation}
In particular, at fixed $s<1$,
$E(s,p)/(p-1/2)^2\to (1-s)/(1+s)$ as $p\downarrow1/2$.
For fixed $s<1$, $E(s,p)$ is strictly increasing in $p$ on
$[1/2,1]$. If only the existence of an atom of mass at least $p$
is specified, the sharp lower bound is $E(s,p)$ (attained by
the binary law $(p,1-p)$); the exact value for an individual
law uses its actual largest atom.
\end{theorem}

We first locate the candidate root independently of any optimum.
For $s<1$ and $h>0$, the function $2d/(h-d)$ increases strictly
on $[0,h/2]$, whereas $R(h-2d)$ decreases strictly. Their
difference is negative at zero and positive at $h/2$.
At $d=\eps h/4$ the two sides are respectively
$\eps/[2(1-\eps/4)]$ and $\eps h/2$; the former is strictly
larger because $0<\eps\leq1$ and $h\leq1$.
Thus the unique intersection satisfies \eqref{eq:robust-root}.
The quadratic is $2Rd^2-(2+3Rh)d+Rh^2=0$, with discriminant
$4+12Rh+R^2h^2$. Rationalizing its smaller root gives
\eqref{eq:robust-main}, including the continuous zero extensions.

\subsection{Projection onto the heavy architecture}

For atom $j$ of mass $w_j$, let $P^j_{i\lambda}$ be the
conditional label weights and $\rho^j_{i\lambda}$ the conditional
states. Write
\[
 r^j_{ib}=\sum_\lambda P^j_{i\lambda}
   \Tr[O^j_{\lambda b}\D_s(\rho^j_{i\lambda})],
 \qquad N^j_{i,(b,y)}=\frac{1+y r^j_{ib}}4 .
\]
The equality $\Pr(j\mid a,x,b)=w_j$ follows from the stipulated
branchwise fairness; the weights of the seed average do not
change by row. The two response coordinates use the same
conditional states and label weights. An independent sender
mixture on one label is absorbed into its state and an
independent receiver mixture into its POVM; a correlated mixture
of entire encoder/receiver pairs is not available inside a
fixed seed atom. All seed sums converge absolutely since
$|r^j_{ib}|\leq1$ and $\sum_jw_j=1$.

For an arbitrary protocol let $D=4\norm{N-M}_{\max}$ be its
aggregate response error. Suppress the selected heavy atom's
index and put $d=D/p$. In row $i=(a,x)$, the main signed deficits
$1-xr^j_{ia}$ are nonnegative in every branch. The aggregate
cross response has absolute value at most $D$ while the other
atoms together can contribute at most $1-p$ in absolute value.
Consequently the single heavy architecture satisfies all four
row constraints
\begin{equation}
 1-xr_{ia}\leq d,\qquad |r_{i\bar a}|\leq t+d .
 \label{eq:robust-heavy}
\end{equation}
Here $\bar a$ is the other basis. These are necessary conditions,
not a claim that arbitrary rowwise tail compensations are
simultaneously attainable. No branch saturation has been
inferred from a positive aggregate error.

For a label observable $O=zI+\boldsymbol v\cdot\boldsymbol\sigma$,
$|z|+|\boldsymbol v|\leq1$ as in \eqref{eq:pauli}. For $s<1$
the spectral floor $\D_s(\rho)\succeq\eps I/2$ gives
\begin{equation}
 1-x\Tr[O\D_s(\rho)]
 =\Tr[(I-xO)\D_s(\rho)]\geq\eps(1-xz).
 \label{eq:robust-floor}
\end{equation}
The trace inequality follows from positivity of $I-xO$ and of
$\D_s(\rho)-\eps I/2$ (equivalently take the positive
congruence by $(I-xO)^{1/2}$); commutation is unnecessary.
Applying \eqref{eq:robust-floor} with the actual row weights
shows that the signed mean center is at least $1-k$ where
$k=d/\eps$. For necessity, each label pair lies in the
rectangle of the two intervals \eqref{eq:rectangle}.
This is solely an enclosure, not a physical assertion of
independent choices of the two coordinates.

\subsection{Quantitative geometry and exclusion of opposite corners}

Assume $s<1$, $h>0$ and $d\leq d_h$; otherwise the desired
lower bound is immediate. Write
\begin{equation}
 L=1-k,\qquad v_0=1-(1+s)k,\qquad
 k=d/\eps<h/4\leq1/4.
 \label{eq:robust-margin}
\end{equation}
In particular $L>3/4$, $v_0>1/2$, and
$v_0-(t+d)=h-2k>0$.

Each of the four signed faces at level $L$ is covered by some
label center, by the corresponding mean-center bound.
One center cannot cover opposite faces. Four faces and at
most three labels imply an adjacent pair on some label.
Coordinate sign reversals and axis exchange, with simultaneous
row relabeling, preserve \eqref{eq:robust-heavy}; choose this
label to be $A=(a_1,a_2)$ with $a_1,a_2\geq L$.
This changes notation, not the physical protocol or its seed law.

In the $Z+$ row let $W$ be the weight outside $A$. Its cross
response on $A$ is at least $v_0$ and all other responses
are at least $-1$. Thus
\begin{equation}
 t+d\geq(1-W)v_0-W,\qquad
 W\geq W_0=\frac{h-2k}{2-(1+s)k}>k .
 \label{eq:robust-outside}
\end{equation}
The strict sign follows from $h-4k+(1+s)k^2>0$ and the
positive denominator. If every outside-$A$ center had
nonpositive $Z$ coordinate, the mean on that row would be at
most $1-W<1-k$, contradicting \eqref{eq:robust-floor}.
Some outside-$A$ center has positive $Z$ coordinate.
The $X+$ row likewise forces a positive $X$ coordinate
outside $A$.

Suppose a label $B$ covered both negative faces. Reverse both
signs and repeat \eqref{eq:robust-outside} at the $Z-$ row
around $B$. Then some outside-$B$ center has negative
$Z$ coordinate. The positive row requires the third label to
have positive $Z$ coordinate (since $B_Z\leq-L$); the
negative row requires the same third label to have negative
$Z$ coordinate (since $a_1\geq L$). With no third label the
positive requirement already fails. Hence opposite corners
cannot supply the two negative faces on a single label.
There must be distinct witnesses $B,C$, and their remaining
coordinates are positive by the two outside-$A$ conditions:
\begin{equation}
 \begin{gathered}
 A=(a_1,a_2),\quad a_1,a_2\geq L,\\
 B=(B_Z,b),\quad B_Z\leq-L,\ b>0,\qquad
 C=(c,C_X),\quad C_X\leq-L,\ c>0.
 \end{gathered}
 \label{eq:robust-geometry}
\end{equation}
No exact scalar saturation, symmetry of row weights or
extremality of the POVMs has been assumed.

\subsection{Positive and negative support inequalities}

For positive centers $z$ use
$U(z)=s+\eps z$, $V(z)=(1+s)z-s$ as in \eqref{eq:UV}.
Put $b_+=U(b)$, $c_+=U(c)$, $u=V(b)$, $v=V(c)$.
Both upper endpoints are positive; the lower endpoints may
have either sign. Let $(X,Y)$ denote generic response coordinates
in the $Z,X$ order, not the basis names.

\paragraph{Positive rows.}
If $c_+<U(a_1)$, the affine half-plane
\begin{equation}
 X\leq c_+
 +\frac{U(a_1)-c_+}{1+V(a_2)}(Y+1)
 \label{eq:robust-support}
\end{equation}
contains all three rectangles: on $A$ use $X\leq U(a_1)$,
$Y\geq V(a_2)$; on $C$ use $X\leq c_+$ and $Y\geq-1$;
on $B$ the right side is positive and $X\leq-v_0$.
Its slope is nonnegative and the inequality survives all
row mixtures. Insert $X\geq1-d$, $Y\leq t+d$ from the
$Z+$ row, then use $V(a_2)-t-d\geq h-2k>0$ to obtain
\begin{align}
 c_+&\geq 1-d-(1+t+d)
       \frac{U(a_1)-1+d}{V(a_2)-t-d},\notag\\
 b_+&\geq 1-d-(1+t+d)
       \frac{U(a_2)-1+d}{V(a_1)-t-d}.
 \label{eq:robust-plus}
\end{align}
If $c_+\geq U(a_1)$ the first bound holds directly since
$U(a_1)\geq1-d$ and the ratio is nonnegative; the second
follows by exchanging axes, with the analogous trivial case.

For $k>0$ write $a_1=L+\alpha k$, $a_2=L+\beta k$ with
$\alpha,\beta\in[0,1]$. Omitting the common factor $1+t+d$,
the sum of the two ratios in \eqref{eq:robust-plus} is
\[
 Q=d\left(\frac{\alpha}{m+n\beta}
          +\frac{\beta}{m+n\alpha}\right),\qquad
 m=h-2k,\quad n=(1+s)k .
\]
It is separately convex in each variable: for fixed other
coordinate each expression is affine plus a nonnegative
multiple of a positive inverse-affine term. Successive chord
bounds give the maximum of the four corner values
$0,d/m,d/m,2d/(m+n)$. Since $m+n=h-d$ and
$2m=2h-4k>h\geq h-d$, the last is largest. If $k=0$ both
original ratios vanish and the same bound holds. Hence
\begin{equation}
 b_++c_+\geq 2(1-d)-\frac{2d(1+t+d)}{h-d}
       =2\left(1-\frac{2d}{h-d}\right).
 \label{eq:robust-P}
\end{equation}
The denominator here retains the shrinking scale $h$;
the proof does not impose equal centers on the arbitrary
architecture.

\paragraph{Negative rows, including signed endpoints.}
Because $b,c>0$, we have $u,v\in(-1,1]$. The functional
\[
 H(X,Y)=(1+u)X+(1+v)Y
\]
has strictly positive coefficients. Its lower bound on
each rectangle is $uv-1$: on $B$ use $X\geq-1$, $Y\geq u$,
and on $C$ use $X\geq v$, $Y\geq-1$; on $A$ both
coordinates are positive and $uv-1\leq0$. Thus the bound
also holds on each actual row mixture. On $Z-$ use
$X\leq-1+d$, $Y\leq t+d$, and on $X-$ use
$X\leq t+d$, $Y\leq-1+d$ to deduce
\begin{align}
 (u-t)(1+v)&\leq d(2+u+v),\notag\\
 (v-t)(1+u)&\leq d(2+u+v).
 \label{eq:robust-negative}
\end{align}
For $S=u+v$ and $\Delta=|u-v|$, the difference between
the two left sides is $(1+t)(u-v)$, so expanding the larger
gives
\begin{equation}
 \begin{split}
 4\max\{(u-t)(1+v),(v-t)(1+u)\}
   &=(S-2t)(2+S)\\
   &\quad+\Delta[2(1+t)-\Delta].
 \end{split}
 \label{eq:robust-delta}
\end{equation}
The last term is nonnegative since $0\leq\Delta<2$ and $t\geq0$.
Division by $2+S>0$ is lawful pointwise, without a uniform
positive margin or an assumption that either lower endpoint
is itself positive. We conclude
\begin{equation}
 u+v\leq2t+4d .
 \label{eq:robust-N}
\end{equation}

\paragraph{Closure.}
For positive $z$, $U(z)=RV(z)+2s/(1+s)$ exactly.
Equation~\eqref{eq:robust-N} implies
\[
 b_++c_+\leq R(2t+4d)+4s/(1+s)
           =2[1-R(h-2d)] .
\]
With \eqref{eq:robust-P} this yields
\begin{equation}
 \frac{2d}{h-d}\geq R(h-2d).
 \label{eq:robust-closure}
\end{equation}
The monotonicity used to locate the root forces $d\geq d_h$;
at $d=0$ the geometry and supports are still valid and
\eqref{eq:robust-closure} is impossible when $Rh>0$.
We have proved $D\geq p d_h$ over all legal architectures and
all countable tails. This is a necessity result for the
enlarged rectangle problem, not an assertion that arbitrary
enclosed coordinate pairs can be realized by one qubit.

\subsection{Physical attainment on the specified unsplit law}

For $s<1$, $h>0$ let $d=d_h$ and set
\begin{equation}
 q_-=t+2d,\qquad q=\frac{q_-+s}{1+s},\qquad
 q_+=s+\eps q=1-R(h-2d)=1-\frac{2d}{h-d}.
 \label{eq:robust-q}
\end{equation}
Then $0\leq q_-\leq q\leq q_+<1$; equalities between the
endpoints are allowed, in particular at $s=0$. On the heavy
atom alone use the three labels of a single fixed receiver
family, with $Z_0=\diag(1,-1)$ and $Q=qI+(1-q)Z_0$:
\[
 \begin{array}{c|cc}
 &O_{\lambda Z}&O_{\lambda X}\\ \hline
 A&I&I\\ B&-I&Q\\ C&Q&-I
 \end{array}.
\]
Every effect is $(I\pm O)/2$. The nonconstant effects are
$\diag(1,q)$ and $\diag(0,1-q)$, so they are positive and
sum to $I$. The two pure inputs $|0\rangle,|1\rangle$
have respective channel outputs
$\diag((1+s)/2,(1-s)/2)$ and its reversal, with $Q$
expectations $q_+,q_-$ respectively. The other response
coordinate on each label is scalar for the same state.

Generate the sender sign by a fair private coin conditional
on every seed and basis. On the heavy atom define
\begin{equation}
 A_0=1-(h-d)/2,\qquad w=\frac{d}{1+q_-},\qquad
 \begin{array}{c|ccc|c}
 i&A&B&C&\text{state on used }B,C\\ \hline
 Z+&A_0&0&1-A_0&|0\rangle\\
 Z-&0&1-w&w&|1\rangle\\
 X+&A_0&1-A_0&0&|0\rangle\\
 X-&0&w&1-w&|1\rangle
 \end{array}.
 \label{eq:robust-weights}
\end{equation}
All weights are nonnegative and normalized (in particular
$0\leq A_0,w\leq1$ from \eqref{eq:robust-root}).
On $A$ send any fixed qubit. These are sender-private choices
of label and state, not choices of a common subbranch.
The receiver's family stays fixed for all rows.
The positive $Z$ row gives
\[
 (A_0+(1-A_0)q_+,2A_0-1)=(1-d,t+d),
\]
by $(h-d)(1-q_+)/2=d$. The negative $Z$ row gives
$(-1+w(1+q_-),q_--w(1+q_-))=(-1+d,t+d)$.
The other two rows exchange coordinates. The physical heavy
joint table is therefore
\begin{equation}
 N^H=\frac14\begin{pmatrix}
 2-d&d&1+t+d&1-t-d\\
 d&2-d&1+t+d&1-t-d\\
 1+t+d&1-t-d&2-d&d\\
 1+t+d&1-t-d&d&2-d
 \end{pmatrix}.
 \label{eq:robust-table}
\end{equation}
This uses actual Born responses of one state on a label for
both settings, not independent endpoint choices.

On \emph{every} existing other atom use the same all-negative-cross
scalar architecture of \eqref{eq:seed-tables}: $A=(-I,-I)$,
$B=(I,-I)$, $C=(-I,I)$ in $Z,X$ order, with row labels
$B,A,C,A$. Send a fixed actual qubit through $\D_s$.
The main responses are exact and all four cross responses
are $-1$. Its joint table is $N^-$ in \eqref{eq:seed-tables}.
Consequently $N=pN^H+(1-p)N^-$ regardless of the number or
relative masses of tail atoms. The combined signed main
deficits are $pd$ and all combined cross responses are
$p(t+d)-(1-p)=pd$. Explicitly the weighted table is
\[
 \frac14\begin{pmatrix}
 2-pd&pd&1+pd&1-pd\\
 pd&2-pd&1+pd&1-pd\\
 1+pd&1-pd&2-pd&pd\\
 1+pd&1-pd&pd&2-pd
 \end{pmatrix}.
\]
Thus all sixteen joint entries have absolute error $pd/4$.
Every original seed atom has been used as it stands, including
unequal countable tails. The heavy family and the tail family
do not require an additional shared coin, and no common
selection between different heavy families occurs. This
proves attainment without relying on compactness for a
countably infinite space of instruments.

\subsection{Uniform quadratic order, endpoints and quantifiers}

When $s<1$ and $h>0$, \eqref{eq:robust-root} gives
\[
 \frac{3Rh^2}{16}\leq d_h\leq\frac{Rh^2}{2},\qquad
 \frac{d_h}{Rh^2/2}
   =(1-d_h/h)(1-2d_h/h).
\]
The lower product bound uses $d_h/h<\eps/4\leq1/4$,
so $(h-d_h)(h-2d_h)\geq3h^2/8$.
With $\eps/2\leq R\leq\eps$ and
$ph^2=(2p-1)^2/p$, multiplication by $p/4$ proves
\eqref{eq:robust-uniform}. Moreover
$0\leq1-(1-d_h/h)(1-2d_h/h)\leq3d_h/h\leq3Rh/2$,
which gives \eqref{eq:robust-relative}. In particular
\begin{align*}
 E(s,p)&=\frac{R(2p-1)^2}{8p}[1+O(Rh)]
       &&(Rh\to0,\ Rh>0),\\
 E(s,p)&=\frac{(1-s)(2p-1)^2}{16p}[1+O(1-s)]
       &&(s\uparrow1,\ p>1/2).
\end{align*}
The second relative remainder is uniform in $p$ and the
first is uniform in the joint small-parameter limit.
At fixed $s<1$ the ratio to $(p-1/2)^2$ tends to $R$.
The relative quotients are not used on zero-error edges.
In particular a linear lower scale $(1-s)(2p-1)$ is false:
at fixed $s<1$, the ratio to this scale tends to zero as
$p\downarrow1/2$. The mechanism is physical: the positive
rows of \eqref{eq:robust-weights} use outside-corner weight
$(h-d_h)/2=O(h)$ with a response loss
$1-q_+=R(h-2d_h)=O((1-s)h)$. Their product is $d_h$.
The negative rows use sender-only label mixing and all other
atoms use the already fixed scalar family. Replacing a
heavy atom by uncounted common subatoms to interpolate exact
and no-seed strategies would be a different operational model.

At $p=1/2$, $h=0$ and the same construction with $d=0,q=1$
is precisely the two opposite-cross scalar architectures of
Sec.~\ref{sec:counted-seed}, with every tail atom assigned
the second family. Nonnegativity proves optimality zero.
At $p=1$ there is no tail and $h=1$; multiplying the root
equation by $1+s$ yields
$2(1-s)d^2-(5-s)d+(1-s)=0$. It follows that the construction
and optimum reduce to \eqref{eq:weights} and \eqref{eq:main}:
$E(s,1)=e(s)$, with the inherited center-rigidity theorem
unchanged. At $s=0$, $R=1$; every step for $s<1$ remains
valid and the construction uses the actual output $I/2$,
in particular $E(0,1)=(5-\sqrt{17})/16$.
At $s=1$ the spectral-floor converse is not used. One label
and actual ideal $Z/X$ eigenstates and projective measurements
as in Sec.~\ref{sec:equality} give $N=M$ on every branch
for any law. Thus the minimum is zero and agrees with the
continuous radical extension. For $s<1,p>1/2$ the root is
strictly positive, consistent with the exact atom ceiling
of Theorem~\ref{thm:counted-seed}; the exact entropy jump
at the identity coexists with continuous approximate error.

Finally, implicit differentiation at $h>0,s<1$ gives
\[
 \frac{\partial d_h}{\partial h}
 =\frac{R(2h-3d_h)}{2+3Rh-4Rd_h}>0
\]
since $0<d_h<h/2$. Both $p$ and $h=2-1/p$ increase
with the actual heavy mass; continuity at $1/2$ and
positivity for larger masses prove the stated strict
monotonicity. If the actual largest atom is $P\geq p$,
its fixed-law minimum is $E(s,P)\geq E(s,p)$, not
necessarily equality. The infimum over laws with an atom
at least $p$ is attained at $(p,1-p)$, omitting the zero
atom when $p=1$. At $s=1$ all such errors vanish.
This proves Theorem~\ref{thm:robust-seed}.

The result complements the distinctions in
Refs.~\cite{gallego,bowles,devicente}: it quantifies a
restricted mixture coefficient in a specified noisy
hybrid communication model, not an unrestricted convexification
or a dimension test. The construction uses commuting states
and effects for the heavy-atom frontier below the noiseless
endpoint. We do not classify fixed laws whose atoms are all
strictly lighter than $1/2$, optimize approximate Shannon
entropy across arbitrary laws, derive an amortized randomness
rate, or infer temporal memory, entanglement, an intrinsically
quantum advantage or statistical confidence from this
single-use exact minimax result.

\section{Consequences and operational scope}\label{sec:scope}
\subsection{Endpoint expansion and exact-support obstruction}
Equation~\eqref{eq:main} is strictly positive for $s<1$. For
fixed $d<1/4$,
$\partial_sG_s(d)=2(1-2d)/(1+s)^2>0$, while $F(d)$
decreases strictly. Comparing equality roots proves strict decrease
of $e(s)$ up to the endpoint. The full curve is analytic in
$\eps=1-s$ near $0$, since \eqref{eq:dstar} there becomes
\[
 d_*(1-\eps)=\frac{2\eps}{4+\eps+\sqrt{16+8\eps-7\eps^2}} .
\]
Substituting $d=a_1\eps+a_2\eps^2+a_3\eps^3+O(\eps^4)$
in $P_{1-\eps}(d)=0$ gives
$1-4a_1=0$, $-a_1-4a_2=0$, $2a_1^2-a_2-4a_3=0$.
Consequently
\begin{equation}
 e(1-\eps)=\frac{\eps}{16}-\frac{\eps^2}{64}
                  +\frac{3\eps^3}{256}+O(\eps^4).
 \label{eq:expansion}
\end{equation}
At $s=0$ the exact error is $(5-\sqrt{17})/16$,
approximately $0.0548058984$, strictly larger than $1/42$
for this normalized causal class. The small-retention right
derivative, recovered by implicit differentiation of $F(d_*)=G_s(d_*)$,
is
\begin{equation}
 e'(0^+)=-\frac{1-2d_*(0)}{4[1+(1-d_*(0))^{-2}]}
         \simeq-0.0531695313 .
\end{equation}

For completeness, no-seed exact non-reproducibility for $s<1$ also
has an elementary support proof, independent of the sharp distance.
For a nonzero positive receiver effect $E$ and a normalized
state, $\Tr[E\D_s(\rho)]\geq (1-s)\Tr E/2>0$ when $s<1$.
An entry vanishes exactly when every used label has zero effect for
that column, since the sum in \eqref{eq:law} is nonnegative.
Permute opposite-sign columns within each receiver basis in $M$:
its zeros are then exactly the diagonal and all off-diagonal entries
are positive. Let $S_i$ be the set of labels of positive sender
weight for row $i$ and $T_j$ the labels with nonzero effect for column
$j$. Exact reproduction would require $S_i\cap T_i=\varnothing$
but $S_i\cap T_j\ne\varnothing$ for $i\ne j$. If $S_i\subseteq S_j$
for distinct $i,j$, the latter condition fails. The four row sets
must therefore be pairwise incomparable under inclusion. A set of
three labels has at most three pairwise incomparable subsets:
neither the empty nor full set can occur in a family of more than
one; among singletons and doubletons, either all sets have one
size or a singleton in a mixed family permits only its complementary
doubleton. The four required incomparable sets cannot exist.
Four labels suffice for exact reproduction at any $s$ by sending
the row identity and implementing scalar effects reproducing its
target conditional probabilities, ignoring the carrier.

The ordinary rank of $M$ is three (eigenvalues $1,1/2,1/2,0$).
The same exact support argument gives nonnegative rank four:
in a putative nonnegative factorization take $S_i,T_j$ as supports
of row and column factors; nonnegativity turns zeros into disjointness.
The four-label trivial upper bound completes the claim.
At $s=0$ the allowed centers reduce to classical response points
in a square; the geometry of their convex hull is related to the
established nested-polygon picture of nonnegative factorization
\cite{gillis}. The normalized row and basis constraints are
essential to our optimized error. In particular the sharp
$e(0)>1/42$ proved here is not a distance bound against unrestricted
unnormalized nonnegative matrices. We make no claim concerning a
historical unnormalized factorization bound for which the original
standalone source is unavailable.

\subsection{Relation to dimension tests, finite memory, and prior tasks}
Gallego \emph{et al.}\ \cite{gallego} distinguish the two cases of
independent devices and pre-established classical correlations;
their linear witnesses focus on the convex hull available with
such correlations. In the no-seed optimization a protocol has a fixed triple of centers
and corresponding physical responses. Allowing shared random
selection of triples, without counting it in the resource,
would change the feasible set and break the common-center
geometry.
Theorem~\ref{thm:counted-seed} makes this caveat quantitative for
the exact target: when the common seed is permitted and counted,
a fair bit suffices and no exact representation at $s<1$ can
have an atom heavier than $1/2$. Theorem~\ref{thm:robust-seed} strengthens this to a finite-error
frontier for any fixed law with a largest atom $p\geq1/2$,
with the exact law-dependent minimum $E(s,p)$ of
\eqref{eq:robust-main}. The proof uses a weighted heavy-atom
projection and not unrestricted convexification; if only an
atom of mass at least $p$ is known, the formula is the sharp
lower bound, with equality possible at that actual mass.
Neither theorem is a general dimension witness, and the
finite-error theorem does not classify lighter-atom laws. Bowles, Quintino and Brunner \cite{bowles} explicitly
address nonconvexity with independent devices and determinant
witnesses. In the setting of four preparations and two binary
measurements the two-dimensional difference determinant can
exclude a classical bit but is not by itself a test excluding
three positive classical labels for this rank-three table.
De Vicente \cite{devicente} gives rank-based dimension bounds
and emphasizes the stronger nonnegative/PSD-rank bounds as well
as the qualitative role of randomness. None of these comparisons
identifies the prescribed noisy qubit plus a counted label with
an unknown single carrier of fixed dimension. Our minimax error
uses the actual channel and the normalized joint table, not
an optimized general dimension witness. We make no general
priority claim.

Fanizza, Lumbreras and Winter \cite{fanizza} study stationary
all-word stochastic processes, positive and completely positive
realizations, and noisy realization-dimension bounds for a
specific repeated-measurement family (Theorem~2 and Sec.~4.2
there). Their spectral constraints concern nonnegative
transition maps and persistent realizations. The one-use
optimization here has neither a stationarity constraint nor a
full word law, so the formula does not classify classical hidden
Markov, quantum hidden Markov or general probabilistic realizations.

For the separate initialized two-qubit exchange process in the
author's T123 Revision~3 \cite{t123}, the normalized initial marginal
and the trace-two three-leg process impose the full operational
condition
\[
 W=\sum_x X_x^A\otimes T_x^{BC},\quad
 X_x\geq0,\quad\sum_x\Tr X_x=1,\quad
 T_x\geq0,\quad\Tr_C T_x=I_B.
\]
Every conditional future factor is a channel Choi operator,
and the decomposition must reproduce \emph{all} complete open-slot
interventions and terminal effects, not merely four preparations
and two binary readouts. Its placement-dependent depolarization
thresholds concern the physical exchange circuit; the exact
five-moment characterization in its Theorem~5 is a hull of
conditional channels with at most six moment atoms (at most 48
labels after its orbit construction), not a three-label capacity
threshold. None of these statements implies the present
single-use error formula, nor does the present result certify
that full comb.

\paragraph{A self-contained comparison with a common-cause process.}
For the printed ideal target of Process~1 in Guo \emph{et al.}
\cite[Supplement, Sec.~A.2]{guo}, take Alice, Bob and Charlie in
the order $A,B,C$. The $8\times8$ rational matrix $\lambda_{ABC}$
there is normalized and commutes with both $X_A$ and $X_C$,
where $X$ denotes the Pauli bit flip. In the $X$ eigenbasis at
$A,C$ its four unnormalized blocks on $B$ are
\[
 \lambda_{ABC}=\frac1{10000}\sum_{a,c\in\{+,-\}}
    P_a^A\otimes M_{ac}^B\otimes P_c^C,\qquad
 P_{\pm}=\frac{I\pm X}{2},
\]
\[
 M_{++}=\begin{pmatrix}1450&-1250\\-1250&1450\end{pmatrix},\quad
 M_{+-}=M_{-+}=\begin{pmatrix}812&-84\\-84&1388\end{pmatrix},\quad
 M_{--}=\begin{pmatrix}1350&850\\850&1350\end{pmatrix}.
\]
These blocks follow by contracting the displayed target matrix
with $\langle a_X|_A$ and $\langle c_X|_C$ on both sides; for
example the $++$ block is the sum of the 16 entries for each
pair of $B$ indices, divided by four. The two commutations
eliminate all off-block coherences. Direct evaluation gives positive
diagonals, determinants $540000,1120000,1120000,1100000$,
and traces $2900,2200,2200,2700$ in the order $++,+-,-+,--$.
Thus the four weights $p_{ac}=\Tr M_{ac}/10000$ sum to one, and
$\rho_{ac}^B=M_{ac}/\Tr M_{ac}$ are genuine local states.
A single two-bit classical register $ac$ drawn with those weights
can feed $P_a^A,\rho_{ac}^B,P_c^C$ sequentially and discard the
outputs of $A,B$, exactly as in the common-cause process of
Ref.~\cite{guo}, Fig.~1. For any chosen local instrument at the
first two stations with effects $E_i^A,F_j^B$ (obtained by the
adjoints of the outcome maps applied to the identity), and a final
effect $G_k^C$, the complete outcome probabilities are
\[
 \sum_{a,c}p_{ac}\Tr(E_i^A P_a)\Tr(F_j^B\rho_{ac})
                  \Tr(G_k^C P_c).
\]
This is exactly the Born law of the printed target. In particular
it matches both the three-outcome POVM of Eq.~(18) in Ref.~\cite{guo}
and the computational-basis intervention, with the same classical
register in both settings. Applying the same stochastic loss or
erasure map to the two full outcome laws preserves equality,
including conditioning on any common positive-probability
retained-event set. This is a sufficient two-bit realization of
the printed ideal common-cause target, not a minimality result,
an apparatus calibration, a claim about the raw measured data,
or an inference about actual loss, crosstalk or repreparation.
It is distinct from our resource-constrained single-use task.
No historical unnormalized robustness calculation is used.
Our target and no-seed proof are specified
self-containedly in \eqref{eq:target}--\eqref{eq:closure};
the exact counted-seed and weighted finite-error extensions
are proved in Secs.~\ref{sec:counted-seed} and
\ref{sec:robust-seed}, respectively.

\section{Conclusion}
For the specified binary-basis task with fair sender sign, no
shared seed, a known depolarizing qubit and at most three
counted classical labels, the normalized maximum-entry cost is exactly
\eqref{eq:main}. A single physical architecture is optimal
at all $s<1$, with its centers forced up to axial symmetry
and label permutation; at $s=1$ one direct qubit suffices
even without a nontrivial classical label. The sharp
near-identity error is linear in $1-s$ with coefficient
$1/16$. The lower proof uses the same row weights on center
and response averages, excludes competing face arrangements,
and handles signed lower endpoints without relying on a
small-retention estimate. Its attaining states actually commute.
With an explicitly counted discrete common seed and branchwise
fairness, exact reproduction for every $s<1$ instead requires
and admits one bit of shared min-entropy and Shannon entropy.
Every feasible seed atom is at most $1/2$; the unique
Shannon-minimizing law is a fair binary distribution,
not a unique instrument. The fair-bit construction uses all
three labels in each branch, and a two-label variant also works.
At $s=1$ the exact seed cost is zero, while the no-seed
approximate error already tends to zero from below the identity.
The entropy jump relies on exact zeros. The weighted
finite-error theorem gives, for each fixed law with
$p\geq1/2$, the sharp minimum \eqref{eq:robust-main},
uniformly of order $(1-s)(2p-1)^2$. At fixed $s<1$ its
leading coefficient relative to $(p-1/2)^2$ is
$(1-s)/(1+s)$. The minimum uses one unsplit heavy-atom
architecture and the same scalar family on every existing
tail atom; it is independent of how the tail mass is
distributed. It gives $E(s,1)=e(s)$ and $E(s,1/2)=0$,
extends continuously by zero at $s=1$, and is increasing
in the actual heavy mass below the identity. A bound on
the atom from below gives a sharp lower bound, not equality
for every qualifying law. We do not classify laws with all
atoms lighter than one half or optimize approximate
Shannon entropy across arbitrary laws.
Thus this is an exact, model-specific classical-label and
noisy-direct-carrier tradeoff, not evidence for an intrinsically
noncommuting resource, an uncontrolled instrument or device,
or a general memory witness.

\paragraph{Reproducibility.}
The accompanying source bundle provides symbolic checks of the
root polynomial, noise-scaled margins, signed-endpoint identity,
normalization and all sixteen physical Born probabilities, exact
support-set enumeration, and the series coefficients. Both
exact endpoint realizations are checked. The counted-seed extension adds an ordered face-type enumeration
and an independent multiset enumeration, exact Born checks of
both seed branches, the optional two-label variant, the one-label
noiseless endpoint, and symbolic checks of physical cross-interval
eigenstates. The three-slot covering histograms are
$84,48,12$ ordered and $16,8,2$ unordered covers with respectively
two, three and four uniquely covered corner faces; the two-slot
case has two unordered covers and the one-slot case none.
The heavy-atom extension adds the genuine R01 and independent
R02 diagnostics: the former checks the generalized root,
margin and signed support identities, all sixteen heavy and
sixteen weighted Born entries, sixteen branch row-basis sums,
and 42 nonzero high-precision examples. The latter uses exact
rational roots and unequal-tail Born tables (12 cases and six
endpoint tables), and an independent rectangle-hull feasibility
check of 30384 center triples below the candidate root, as well
as 12 boundary hulls and their subroot infeasibility checks.
These finite hull tests concern a relaxation and do not replace
the analytic all-architecture converse or physical attainment.
These checks accompany, rather than replace, the continuous
physical and countable-seed arguments.
The analytical proof,
not a numerical grid or optimizer, establishes the minima and
rigidity. No external data are required.

\section*{AI assistance}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author’s direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}